\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact dynamic interval scheduling with polylogarithmic update time},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks[1]
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\botm}{\bot}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\scan}{\mathcal T}
\newcommand{\tagged}{\widehat{\mathcal T}}
\newcommand{\wt}{\widetilde O}
\newcommand{\key}{\mathcal K}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\title{Exact dynamic interval scheduling with polylogarithmic update time}
\author{}
\date{\vspace{-1.5em}December 2026}

\begin{document}
\maketitle

\begin{abstract}
We maintain the maximum number of disjoint intervals on one machine
under insertions and deletions. For fixed capacity $n$, our deterministic
online algorithm returns the exact optimum in amortized $O(\log^3 n)$
time per edit using $O(n)$ words, including temporary storage.
All greedy scans that take a deleted job share a final finish. We use
this fact to repair greedy transition maps. Storing explicit runs only
for scans taking at least two jobs keeps all versions and temporary
copies in linear space. We prove the result in Lean for a comparison
machine, including handle allocation and reclamation.
\end{abstract}

\section{Introduction}

A new interval can become the next greedy choice of every job in a
long list. Deleting it restores all the old choices. How quickly can
we maintain just the size of an optimal schedule, even if an adversary
repeats this change indefinitely?

We consider unweighted intervals on one machine. Jobs occupy
$[\ell,r)$ with $\ell<r$. Two jobs are compatible if the finish of
either is at most the start of the other. Intervals may coincide,
nest or touch. Write $\OPT$ for the maximum number of pairwise
compatible live jobs, with value zero for an empty collection.

\subsection{Model and result}

Let $n\ge1$ be a fixed capacity, $m\le n$ the initial number of jobs
and $T$ the number of edits. Put
\[
 d=1+\lfloor\log_2 n\rfloor,\qquad L=d+1=1+\ceil{\log_2(n+1)}.
\]
The initial list receives handles $0,\ldots,m-1$ in order. Insertion
below capacity supplies two endpoints and returns a free handle in
$[0,n)$. Deletion names a live handle, which may later be reused.
Each operation sees only the current state and request. The client
may choose the next request after seeing the reply.

\begin{theorem}\label{main}
There is a deterministic online algorithm that reports $\OPT$ at
initialization and after every legal edit. For every finite sequence
the preprocessing and total times are respectively $O((m+1)L)$ and
$O((m+1)L+TL^3)$. The peak space is $O(n)$ words. A separate read
of the answer costs $O(1)$ worst-case time.
\end{theorem}

We use a comparison machine with constant-size records and indexed
arrays. Endpoints belong to any decidable strict total order.
A key, or a stable reference to it, occupies one word. Comparison and
copying take constant time. One word also suffices for a pointer or an
$O(L)$-bit index or counter. We allow word arithmetic, including
shifts, multiplication and halving, indexed reads, append at a cursor,
following a reference, and allocating or releasing a record, all in
constant time. Addresses may be reserved without initializing unused
locations. Section~\ref{machine} gives the precise operational units and
the numerical bounds proved in Lean. The guarantees include temporary
data, all answers and release of the last state. A client retaining
old outputs pays for its own copies.

\subsection{Previous bounds}

The compatibility forest of Gavryushkin, Khoussainov, Kokho and
Liu~\cite{gkkl} represents greedy choices. Their query asks whether a
given interval belongs to the greedy solution. Their general update
bound depends on the maximum overlap $\Delta$. Gawrychowski and
Pokorski~\cite{gp} gave a sublinear amortized bound for exact cardinality
without an overlap restriction. The comparison below distinguishes
the query types. The times are amortized except for the last read.

\begin{center}
\small
\begin{tabular}{@{}llcl@{}}
\toprule
Method & Update & Query & Output\\
\midrule
Gavryushkin et al.\ (2014) & $O(\Delta L^2)$ & $O(L)$ & Membership\\
Gawrychowski--Pokorski (2022) & $\wt(N^{1/3})$ & $\wt(N^{1/3})$ & Cardinality\\
Theorem~\ref{main} & $O(L^3)$ & $O(1)$ & Cardinality\\
\bottomrule
\end{tabular}
\end{center}

Here $\wt$ suppresses logarithmic factors. Theorem~3 of the full
version of~\cite{gp} uses $N$ operations. For a matched comparison,
start empty, take $T\ge1$ edits with a query after each and set
$n=T$, $N=2T$. Even on their distinct-endpoint subcase, the bound here
is $O(T(1+\log T)^3)$ in total. We compare upper bounds and make no
optimality claim. Approximate interval packing~\cite{hnw} allows error.
The weighted and multiple-machine problems in~\cite{gp} have different
objectives or feasibility constraints.

\head{The cube-root balance.}
In the forest, the parent of a job is the job of least finish starting
at or after its finish, or a sentinel. Path lengths give greedy counts.
Within a part one can retain the inclusion-minimal intervals, whose
starts and finishes occur in the same order. Under deletions, a surviving
minimal job stays minimal. A removed one can expose a run of new minimal
jobs, each exposed at most once. Its old children are consecutive.
Their new parents occur in order among the exposed jobs and the next
old neighbor or sentinel. Ordered child lists and dynamic trees permit
a whole consecutive group to change parent together.

For parts of size $B$, the method of~\cite{gp} separates this decremental
index from a buffer of $b$ recent insertions. It tabulates exits through
buffered jobs, renews a part after $b$ insertions and follows exits across
parts to answer a query. Ignoring logarithms and rounding, these costs
are $b$, $B/b$ and $N/B$, respectively. Equating them gives
$B=N^{2/3}$ and $b=N^{1/3}$.

\head{Proof outline.}
We partition by finish and keep an entire greedy transition for each
prefix of a logarithmic number of batches. New insertions produce a
new prefix. Only deletions can change a surviving prefix. One deleted
job singles out a terminal value in each affected block, and the
number of new cuts needed to repair its transition telescopes.
A second argument is needed for space. Many versions can share one
map, yet splitting it repeatedly can allocate more than linear space.
We bound the copies by pairing the number of changes in one version
with the number of distinct terminals in another. Sections~2--4 prove
these two estimates. Sections~5--7 apply them to the actual operations,
including collection, and relate them to the formal execution.

\section{Transitions and versions}

Order the live jobs by the token $(r_i,k_i)$, where $k_i$ is the
handle. For a consecutive block, let $P$ be its live jobs in this order.
Given input $x$, scan $P$, accepting a job if $\ell_i\ge x$ and
setting $x\gets r_i$ on acceptance. Write $\scan_P(x)=(c_P(x),F_P(x))$
for the number accepted and the final input. On accepting nothing
it returns $(0,x)$. For concatenation,
\[
 \scan_{UV}(x)=
 \big(c_U(x)+c_V(F_U(x)),\, F_V(F_U(x))\big).
\]

\begin{lemma}\label{band}
The scan is optimal subject to starting at or after $x$. Restrict
inputs to $x\le B$, where every job of $P$ finishes at or after $B$.
There are at most two counts, in nonincreasing order. Within each
constant-count interval the terminal $F_P$ is nondecreasing.
\end{lemma}
\begin{proof}
Any feasible set can be listed by increasing finish since jobs have
positive length. The first greedy finish is at most the first finish
of any such list. Inductively, after $j$ choices the greedy finish
is no later than the $j$th finish of any feasible list of length at
least $j$. All jobs skipped before the last chosen one are then
infeasible. This gives optimality, including ties. Increasing the
initial threshold from $a$ to $b\le B$ removes at most the first
choice of the old list, since its finish was at least $B$. Feasibility
can only decrease. For equal positive counts apply the finish
comparison to the list from $b$ at threshold $a$. For zero use the
identity.
\end{proof}

\head{Spatial decomposition.}
At the beginning of an epoch build a binary search tree with one
separator per initial token. Insert a separator on every insertion
and keep it through deletion. Equal separators are allowed. Route
a live token left when strictly smaller than a separator, right
otherwise. Each job reaches an external gap. Its token occurs among
the separators, so the last lower bound encountered on the path is
that token. Distinct live tokens therefore occupy distinct gaps.
This argument still applies when a handle and its old finish recur.

The root has input bound $\botm$, smaller than every endpoint. The
left child inherits the bound and the right child's bound is the
separator finish $C$. Every separator in a region is at least its
lower fence, so $B\le C$ at an internal node of bound $B$. Left jobs
finish at most at $C$ and a left terminal is an admissible right
input. The bound of an unchanged subtree stays fixed.

For reasoning fix all endpoint values in a finite epoch and order the
symbols $\botm$ and $t^-,t,t^+$ for each such value $t$, ordered first
by value and then as displayed. Real endpoints are centers. The input
domain of a node consists of all symbols up to its bound. This finite
order gives a meaning to adjacency even for dense keys. The algorithm
uses known comparisons only. Section~\ref{search} verifies how the
boundaries are obtained.

\head{Temporal decomposition.}
After every $n$ edits start a new epoch from the live jobs. Its
baseline batch consists of all those jobs. Thereafter count
\emph{every} edit, including deletions. Each edit creates a singleton
time interval with one inserted job or an empty batch. Merge adjacent
equal widths at the recent end as in a binary counter. Retain just
the final merged batch, consisting of the union of live members.
Surviving widths are distinct powers of two, decreasing from oldest
to newest. For each batch keep a frame for the prefix ending with
that batch. The baseline has its own frame. While a frame survives,
its prefix changes only by deletions. A width-$s$ frame contains at
most $s$ new jobs at birth and sees at most $s$ further edits through
its retirement. The baseline has rank $d+1$, hence width $2^{d+1}$, larger than the
number of edits before the next reset. It never enters a carry.

\head{The two maps.}
Fix a frame and a spatial node. The prefix $P$ there comprises its
own batch $X$ and the preceding prefix $D$ in event order. The
baseline has empty $D$. Store a shared complete map
\[
  \tagged_P(x)=
   \begin{cases}\scan_P(x)&c_P(x)\ge2,\\ *&c_P(x)<2.\end{cases}
\]
A star is a suffix tag. On that suffix the first feasible job gives
the exact one-job answer, or its absence gives $(0,x)$. A node is
\emph{high} for $P$ if $c_P(\botm)\ge2$. High nodes are upward closed
by inclusion. A low node and all its descendants can use implicit
all-star maps.

For the proof give the node a list $A$ of anchors. Initially include
the local batch finishes. Append the finish of each subsequent deletion
in the prefix at this node. Define
$\key_P(A)=\{F_P(e):e\in A\}$ using the unrestricted scan for these
auxiliary inputs. A parent includes both child lists with multiplicity. All anchors
are finishes from the region and are at least its lower fence. Rebuilding
a spatial region may discard its historical anchors and retain just
the live batch finishes. This respects inclusion in unchanged ancestors.
The lists are never needed at run time.

A sparse map is blank or painted at each input. A paint must equal
the exact pair, have count at least two, and have terminal in
$\key_P(A)$. A blank at count at least two certifies that the scan
uses no job of $X$. At lower counts it carries no obligation. Require
paint status to be constant on each fiber of an explicit pair, namely
the interval of inputs having that pair. We call this saturation.

\begin{lemma}\label{inherit}
Overlaying the paints on $\tagged_D$ gives $\tagged_P$. Extending
a paint across its entire fiber preserves the conditions.
\end{lemma}
\begin{proof}
A blank high-count execution is unchanged on removing $X$. At a
low count $D$ can only have a lower or equal optimum, so both tags
are stars. The terminal condition for a paint is the same throughout
its fiber. Lemma~\ref{band} makes each fiber consecutive.
\end{proof}

If the local batch is empty during construction, reuse the base with
a blank mask. Otherwise create a private pair of maps at high nodes.
Low nodes still need indices for their jobs. During a deletion even a
node without local batch members may acquire a new pair of maps. That
case will receive load from the deletion itself.

\section{Repair by directed splits}

\begin{lemma}\label{dirty}
Delete $i$ from $P=UiV$, giving $Q=UV$. Put $y=F_V(r_i)$. Every
execution with old terminal different from $y$ keeps its entire list
and pair. If the new list of anchors $A'$ contains $A$ and $r_i$,
then $\key_P(A)\subseteq\key_Q(A')$.
\end{lemma}
\begin{proof}
If the execution skipped $i$, nothing changes. Otherwise it entered
$V$ at $r_i$. For an old anchor in the second case the terminal
$y$ is recovered by starting $Q$ at $r_i$, since every start in
$U$ is strictly smaller than $r_i$. In the first case use the same
anchor.
\end{proof}

The dirty terminal $y$ can be propagated up the deletion path.
Start at $r_i$. Coming from the right preserves it. Coming from the
left applies the unaffected right transition, since the value is at
most the separating finish. This calculation works also at absent
pages. An old private page retains both its old roots until its repair
is complete.

\head{Witness test.}
For a child with constant count on $[a,b]$ ask for either absence of
batch use throughout the span, or a witness $z$ with
\[
 c_P(a)>0,\qquad z\in\key_P(A),\qquad F_P(a)\le z\le F_P(b).
\]
At count zero return absence. At count at least two take any paint
intersecting the span, returning absence if none exists. At count one
look for any active batch finish in the closed terminal span. If an
execution uses the batch, its sole job supplies such a finish. Conversely,
no start in the block can be at least $F_P(a)$, since this would allow
two jobs from $a$. Thus every such finish $z$ has $F_P(z)=z$ and is
a valid witness. In particular a hit need not be achieved by any
execution in the span.

Let the new children be $U,V$. Suppose the left count is constant
on $[a,b]$ and the total count is constant there too. Put
$d=F_U(a),e=F_U(b)$. We have $d\le e$ and the right count is constant
on $[d,e]$ by monotonicity and equality at its endpoints. Apply both
tests. If they both report absence, no parent execution uses a batch
job. A left hit $z$ gives parent witness $F_V(z)$ by composition on
the left anchor. A right hit gives the same witness at the parent,
since its anchor is at least the separating finish and skips all left
jobs. Both values are between the parent endpoint terminals by
Lemma~\ref{band}. We may prefer the left hit.

\head{Finding a split.}
Use the lexicographic order of $(-c,F)$. A differing count gives a
jump immediately before the first input attaining the smaller count
on a bracket. For a nondecreasing terminal $F$ with
$F(a)\le z\le F(b)$ and $F(a)<F(b)$, split just before the first
input with $F\ge z$ if $F(a)<z$, and with $F>z$ otherwise. This
gives a strict adjacent rise whose closed span contains $z$. In
a composition, after fixing the left count, invert the appropriate
threshold in the right child and take the first left terminal reaching
that input. The right threshold is bracketed by $d,e$, the left
threshold by $a,b$. This works even when the left map skips the
right threshold. For a total count jump subtract the left count
from the target count before the right search.

\head{Fresh rule.}
On an input interval first split on a left count difference and then
on a total count difference. If both counts are fixed and the total
is below two, clear to the new base. Otherwise perform the two child
tests. On absence clear. On a hit with equal endpoint terminals,
paint the common pair. The common terminal must equal the witness.
On a hit with distinct terminals split at the rise found above.

\head{Deletion rule.}
If the first old pair is tagged, clear the interval. If only the last
is tagged, split before the first tag. Otherwise split on any old
count difference. For a fixed explicit old count, keep the old
restriction if $y$ lies outside the closed terminal span. When it is
inside and the terminals differ, split at a rise across $y$. In the
remaining case the entire old pair is constant on the interval.
Use the fresh rule there. After \emph{any} split, start each recursive
call with the deletion rule in a revision, and with the fresh rule
in a construction.

\begin{lemma}\label{repair}
The rules terminate and produce a valid pair of maps after
saturation. They use only child queries, old explicit maps, batch
searches, and the updated base.
\end{lemma}
\begin{proof}
Every split produces two strictly shorter nonempty intervals. All
fresh clears are justified by absence or the star rule. A fresh
paint has the required witness. Old tags stay tagged by optimality.
On a kept interval Lemma~\ref{dirty} preserves avoidance and paint
validity. Such an interval retains its full map as well as its mask.
Assemble all instructions, restricting the two old maps on a keep,
using the new complete base and blank mask on a clear, and setting
both constants on a paint. Lemma~\ref{inherit} and saturation finish
the proof. At a gap every input is tagged and no recursion is needed.
\end{proof}

\head{Example.}
Consider the following consecutive block with lower fence $2$.
The jobs in finish order are $[0,3)$, $[2,4)$, $[3,5)$, $[4,6)$
and $[5,7)$. Delete $[4,6)$ first and then $[3,5)$. The table lists
the transitions at three inputs, with each entry giving the count
and terminal.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Input & Original & Delete $[4,6)$ & Also delete $[3,5)$\\
\midrule
$0$ & $(3,7)$ & $(3,7)$ & $(2,7)$\\
$1$ & $(2,6)$ & $(2,7)$ & $(2,7)$\\
$2$ & $(2,6)$ & $(2,7)$ & $(2,7)$\\
\bottomrule
\end{tabular}
\end{center}
In the first deletion $y=6$, so one can keep the old value at $0$.
In the second, $y=7$ even though the deleted job ends at $5$. All
three old answers now have this terminal. Only the first changes.
The deletion test deliberately allows false positives.

\subsection{A potential counting adjacent changes}

At a fixed node and frame let $\Phi$ count the adjacent pairs
$x,x'$ of the input order for which
\[
 c(x)=c(x')\ge2,\qquad F(x)<F(x'),\qquad
 [F(x),F(x')]\cap\key_P(A)\ne\varnothing .
\]
Write $t$ for the number of distinct terminals at a high node, and
zero at a low node. For a deletion let $g$ be the number of new
counted adjacencies absent before the deletion.

\begin{lemma}\label{cuts}
At a fixed domain,
\[
 \Phi\le4\min(|A|,t),\qquad
 g+\Phi_{\rm old}\le\Phi_{\rm new}+4 .
\]
A fresh page takes at most $5+2\Phi$ rule visits. A deletion takes at
most $15+2g$, hence at most
$23+2\Phi_{\rm new}-2\Phi_{\rm old}$ visits.
\end{lemma}
\begin{proof}
Each witness straddles at most two strict rises per count band, one
on either side if equality occurs. There are at most two bands. The
same argument using the smaller endpoint terminal of each rise gives
the bound by $4t$. A lost adjacency must have an old endpoint with
terminal $y$, by Lemma~\ref{dirty}. There are at most four of these.
When the page becomes low every previously explicit execution must
have taken the deleted job, so all had the same terminal and the
old potential was zero.

Fresh splits use at most one left and one total count jump, and
otherwise a counted adjacency. In a revision add one old count jump
and at most four old rises across $y$. A fresh witness split in
a revision occurs where the old pair was constant and so consumes a
new adjacency. A dividing adjacency is interior to neither child and
can be consumed only once. A binary recursion with $h$ splits has
$h+1$ instructions and $2h+1$ visits.
\end{proof}

For a local lifetime beginning with $k$ batch members and experiencing
$q$ prefix deletions, telescope to obtain
\begin{equation}\label{life}
 \Phi_{\rm initial}+\sum g\le\Phi_{\rm last}+4q\le4k+8q .
\end{equation}
If the page is dropped upon becoming low, extend the lifetime with
a final zero potential. This does not require a last repair.

\section{Packing and transient space}

\head{Balancing the domains.}
Write $s$ for the number of separators in a subtree. Require each
child to have at most $3s/4$ separators. Median construction achieves
this condition, and Section~6 describes insertion. During an epoch
there are at most $2n$ separators and the height is $O(L)$.
Give the root integer volume $\max(1,4s)$. At a node of volume $m_v$
with child sizes $i,j$, give the left child
$\max(1,4i,\ceil{m_v/4})$ and give the right child the remainder.
Both volumes are between a quarter and three quarters of $m_v$ and
dominate $\max(1,4i)$ and $\max(1,4j)$ respectively. Indeed
$4i,4j\le3s$, $i+j=s-1$ and $m_v\ge4s$. Thus each gap has unit
volume or more. When analysing a subtree alone one can restart this
assignment at its root.

\head{Loads and terminals.}
For one frame and one pass choose additive loads $a_v$ dominating
the sizes of the anchor lists. At birth each batch member contributes
one along its path. A deletion from the prefix contributes at most
one along its path, including when the deleted job belongs to the
batch. A replacement below a node can reset the replaced lists to
the live batch finishes. The new sum of the child list sizes never
exceeds the parent's allowance. Any slack can be sent down either
child, giving equality in the load sum. In a spatial replacement
we allow a further unit along the replacement path to pay for copying
ancestors, even with an empty batch. Thus a width-$s$ frame needs
total load $O(s)$ through its last repair. The lists and loads are
used only in the proof.

At a high node every admissible input selects a job by
Lemma~\ref{band}. Hence $1\le t_v\le m_v$, as every distinct
terminal is a finish of some job. For either high child $w$,
$t_v\le t_w$. Every parent scan enters $w$ at an admissible input
and its remaining suffix applies a fixed function to the terminal
there. This argument would fail for the identity part of an
untruncated low transition.
\begin{lemma}[Packing]\label{pack}
Suppose each child has between one quarter and three quarters of the
parent volume. For any fixed prefix and \emph{any} nonnegative
additive load of total $a$ on a tree of volume $m$,
\[
 \sum_{v\ \mathrm{high}}\sqrt{a_v t_v}\le64\sqrt{am}.
\]
\end{lemma}
\begin{proof}
Stop at the first low nodes, setting $u_v=4m_v$ there and $u_v=t_v$
at high nodes. The index $u$ cannot decrease on descent, by balance
at low exits and the preceding terminal argument otherwise. Define
$E_v=2\sqrt{a_vm_v}-\sqrt{a_vu_v}$. It vanishes at the exits.
At a high node with children $1,2$ the difference is
\begin{align*}
 E-E_1-E_2
 &=2\big(\sqrt{am}-\sqrt{a_1m_1}-\sqrt{a_2m_2}\big)\\
 &\quad+\big(\sqrt{a_1u_1}+\sqrt{a_2u_2}-\sqrt{au}\big).
\end{align*}
Both parentheses are nonnegative by Cauchy--Schwarz and monotonicity.
If $a=0$ there is nothing to pay. If a child has at most $a/256$
load, the sum subtracted in the first parenthesis is at most
$(1/16+\sqrt{3/4})\sqrt{am}$. This pays $\sqrt{au}/32$. Otherwise
one load is at least $a/2$ and the other is at least $a/256$, so
\[
 (\sqrt{a_1}+\sqrt{a_2})^2\ge (1+2/\sqrt{512})a
 \ge (1+1/32)^2a .
\]
The second parenthesis then suffices. Sum over the tree and use
$E_{\rm root}\le 2\sqrt{am}$.
\end{proof}

In particular $\sum t_v=O(m)$ on a tree of volume $m$, by setting
$a_v=m_v$. The sum of the packing bounds for all frames is $O(n)$.
Indeed the root volume is $O(n)$ and the sum of $\sqrt{s}$ over the
geometrically spaced widths, including the baseline, is $O(\sqrt n)$.
The same load may be paired with terminal counts from another prefix,
even when its high nodes are different.
\head{Run counts.}
A complete truncated map has at most $2t_v+1$ runs. Each witness
terminal permits at most two painted pairs. Saturation therefore
bounds the painted runs by $2\min(a_v,t_v)$ and the total sparse runs
by $4\min(a_v,t_v)+1$. Lemma~\ref{cuts} bounds the number $k_v$ of
instructions at a private high page by $8+4\min(a_v,t_v)$, using the
\emph{new} state since $g\le\Phi_{\rm new}$. Thus the total number of
private records, sparse runs and instructions in a pass with one
repair per page is linear. A separate bound is needed for sharing
the complete maps.

\begin{lemma}[Bulk application]\label{bulk}
Given $k\ge1$ consecutive instructions and a constant number of
source AVL trees with $r$ runs altogether, application with coalescing
and saturation takes $O(k+\sqrt{kr})$ time and new words, including
temporary copies. It also takes $O(kL)$ in this setting.
\end{lemma}
\begin{proof}
Divide the instructions by number at their median boundary. Split
every source there, recurse on both sides, and join. One instruction
uses pointers to clipped sources or constants. A kept interval is
already saturated internally, and so is a clear or paint. At a join
only a single fiber can cross the boundary. If the two explicit
boundary pairs agree and just one is marked, extend the paint across
the other part of the common fiber. The full maps locate its two ends.
Merge equal neighboring runs in both maps.

Use path copying for AVL split and join~\cite{join}. Joining by
descending the taller spine to the height of the shorter tree and
rebalancing costs one plus the height difference. Splitting along one
path uses such joins on each side. Their height differences telescope
up to a constant per level, since the accumulated result has at least
the height of the last attached subtree and at most the original
height plus one. Splitting a run creates at most two pieces. With
$k'$ instructions and $r'$ input runs an output has $O(k'+r')$
runs. A source boundary is restricted to one part unless it is an
instruction boundary, and each saturation join adds at most a constant
number. Thus the fixed number of searches, splits and joins at
this recursion node costs $O(\log(2+k'+r'))$ time and words.

At depth $i$ the total source size is at most $r+O(2^i)$ since each
split divides at most one run per tree. The instruction sizes sum to
at most $k$. By $\log(2+z)=O(\sqrt{1+z})$ and Cauchy--Schwarz, that
level costs $O(\sqrt{2^i(r+k)})$ for $i\le\ceil{\log_2 k}$. Summing
the geometric series gives the first estimate. The $O(k)$ nodes
each cost $O(L)$, giving the second.
\end{proof}

The three sources are the two old maps and the updated complete base.
For construction use empty old maps. The source count is
$O(1+t_v^{\rm old}+t_v^{\rm base})$. Sum Lemma~\ref{bulk} over the
pass. The linear terms sum to $O(n)$. In the square roots use
$k_v=O(a_v)$ and apply Lemma~\ref{pack} to the same loads in each of
the two source prefixes. The constant under the radical contributes
$O(k_v)$. Thus a deletion allocates $O(n)$ words before any releases.
A spatial rebuild uses only new bases inside the new tree, and a carry
constructs just its final frame. An epoch reset constructs one fresh
baseline. Each edit has a bounded number of such passes. Even
unbalanced repair recursion needs only a linear worklist, which can
be reused page by page.

One more application pays for the spatial indices, including those
at low nodes. Use the proof of Lemma~\ref{pack} with $u_v=1$ at
every internal node and $4m_v$ at the gaps. It bounds the sum of
$\sqrt{a_v}$ over internal nodes. Every copied internal node has
load at least one. A call returning immediately, including a gap
or an empty batch, costs one additional unit and has a visited parent
unless it is the root. A root per frame adds only $O(L)$. These
estimates count new allocations per pass. Section~6 bounds the
accumulation of old versions.

\section{Indices and implementation}\label{search}

\head{Handles.}
Keep a stack of free handles below a high-water mark, initially $m$
with an empty stack. On deletion push the handle. On insertion pop if
possible, otherwise issue the high-water mark and increment it. The
live and free handles partition the integers below the mark. If the
stack is empty and insertion is legal, the mark is less than $n$.
A sparse binary trie of depth $d$ stores the job at a live handle.
A lookup or assignment uses $O(L)$ steps. Retain empty positions
until the end of the epoch if needed. Even the complete trie has
fewer than $2^{d+1}\le4n$ nodes. Only accessed paths are initialized.

\head{Spatial indices.}
Each frame has five roots over the same spatial partition. The first
two give the complete map at each node and the maximum start of
the prefix in that region. The last three give the mask, maximum
finish among batch members, and a tree of the members themselves
with subtree counts. Use a bottom marker for an empty maximum and
store a nonempty maximum $u$ as the strict upper marker $u^+$.
An absent branch has default empty entries. Where the batch is empty,
the frame can borrow the first two roots from its base and set the
other three to empty. Roots of unchanged subtrees can also be copied
individually. The complete map is directly available in each frame,
so a query does not recurse through older versions.

To find the first feasible job, descend left if the input is below
the left start marker and right otherwise, testing the final gap.
A failed search returns no job. The same procedure on batch finish
markers finds the first batch finish at least a given threshold.
Comparing it to the upper end of a span implements the one-job witness
test. Two successive feasible-job searches starting at bottom detect
a high region. Positive length prevents the first job from being
returned again. For a threshold $z$, the largest start among jobs
finishing strictly before $z$ is a prefix maximum. At a fence $C<z$,
include the left summary and recurse right. Otherwise recurse left.
A gap needs just one comparison. Equality at $C$ is safe since the
entire right subtree then finishes at or after $z$. Each procedure
takes $O(L)$ time.

\head{Inversion.}
Use coalesced runs in AVL trees, with a dividing input at each
internal node and summaries for the extreme values and a sample
paint if present. One path suffices for a point or an ordered
lower bound. To find an intersecting paint, descend to the first
divider inside the bracket and search the suffix of the left side
and prefix of the right side. A fully covered subtree supplies its
sample in constant time. Only two boundary paths are needed.
The inverse query with target $(k,z)$ finds the first input with
count less than $k$ or count $k$ and terminal at least $z$.

For the complete inverse treat the star as larger than every explicit
pair. At target count at least two this suffices. For count one,
restrict to the star suffix and pass the largest start of any job
whose finish is less than the target time $z$. For a strict search
use finishes at most $z$. Indeed, exactly those jobs could make
the first feasible finish fail the threshold. At target count zero
pass the maximum start of all jobs and also reach $z$, or pass $z$
for a strict search. An empty maximum gives no restriction. Take
the maximum with the first tagged input. All searches are bracketed.
Old-state searches need only explicit pairs and the first star.

A strict terminal test uses a real witness. Passing a real start or
finish $t$ gives $t^+$. A weak threshold in a lifted search may
already be a plus position. An identity portion then uses that same
position. A zero count comparison at the bottom can use the first
input directly. Thus a dividing right endpoint of the left interval
and the next initial point have form $(t^-,t)$ or $(t,t^+)$.
Input caps are centers or bottom. Inductively every split and every
old run boundary is available from current or retained keys.
One may reason on the final finite symbol order of the epoch since
none of the searches has to enumerate its intervening symbols.

\head{Building a frame.}
Partition the batch list at the current separator, recurse on the
two parts with the corresponding base roots, and assemble the five
new entries. Empty parts borrow the base immediately. A nonempty
gap contains just one job. At internal nodes build the locators and
owner entry even at low count. The high test alone decides whether
to invoke the page rule. This distinction lets an operation higher
in the tree ask about a one-job span deep inside a low region.
The partitions cost linear time in the local list length. They
can release the input before descending, holding only disjoint
remaining lists and the active split. The sum of these lengths is
at most a constant times the batch size. Membership follows a token
path. To list a batch, traverse its owner tree, pruning zero counts.
Each visited nonempty node lies on a member path, so traversal and
concatenation by copying a child list take $O(1+bL)$ time for $b$
members. At most a constant number of lists for any current merge
and disjoint pending sublists are needed.

\section{Updates, total work and collection}

After each edit the trie and disjoint batches describe the same live
jobs. For every frame and region, the two maps obey the page invariant
of Section~2 and the three indices describe their specified sets.
The newest root at bottom gives the cached optimum. Initialization
labels the input, sorts the tokens by mergesort, builds a median tree
and the trie, and applies the frame construction to the initial list
with empty base.

\head{Insertion.}
Insert the new token into the separator tree, even if an equal
separator survives. If balance would fail, reconstruct the highest
violating subtree by median splits of its ordered tokens including
the insertion. Otherwise the replaced region is a single gap.
Keep the incoming fence and use the unchanged surroundings.
Before introducing the new job in a frame, reconstruct this region
in each old frame, oldest first. Enumerate only the local members
of that frame and build on the already transported older prefix.
On the path back up, reconnect siblings, recompute the summaries
and keep the old maps. At each such ancestor the lists of live jobs
and the input domain have not changed. New child anchors are included
in the old parent list. Ancestor paints remain valid even if some
child paints disappear.

\head{Deletion.}
Read the old job from the trie, clear its slot and keep all separators.
Find the owner by following the token path in successive frames,
starting with the newest. Repair the owner and unwind towards the
newest, so the updated base at each repair is available. In each
affected frame the destination gap becomes empty. Ascend from the
gap, reusing the other sibling, passing the dirty terminal as in
Lemma~\ref{dirty}, rebuilding both locators and the owner count, and
applying the deletion rule at each still high node. Add the deleted
finish to the proof list at each node on that path. The old complete
and sparse roots are readable until this repair ends. A newly low
node skips the rule. Its old potential was zero by Lemma~\ref{cuts}.

\head{Carry and reply.}
Start a carry with the new job on insertion and with an empty list on
deletion. Consume frames of equal rank from the newest end, gathering
their surviving members. Construct only the final new frame against
the remaining prefix. The counter identity and the partition by owner
are preserved. At age $n$ enumerate the live owners and reinitialize
the spatial tree, trie and frames, keeping all live handles. At earlier
ages a storage collection may intervene as described below.
Lemmas~\ref{inherit} and~\ref{repair}, applied bottom up and oldest
first, prove the invariant by induction on these operations. Finish by
evaluating the newest complete root at bottom, including a first-job
search if tagged. Lemma~\ref{band} gives the exact answer in $O(L)$
time, included in the edit. Reading the cache later is constant time.

\subsection{Time over arbitrary sequences}

A repair visit costs $O(L)$ by Section~\ref{search}. Lemma~\ref{bulk}
allows $O(L)$ per instruction for assembly. A page construction or
repair incurs a constant number of further searches and record operations
per visited spatial node. Tests at gaps and skipped subtrees are
included by charging at most two children to their parent.

\head{Temporal batches.}
For a nonbaseline frame of width $s$, the sum of local member counts
at birth is $O(sL)$, since each member is on one spatial path.
Throughout the lifetime, including the edit that consumes the frame,
deletions affect $O(sL)$ nodes. Apply \eqref{life} to the local
lifetimes. A node initially borrowing the base may use $k=0$, since
its paint is blank and its initial anchor list is empty. If a region
is reconstructed, charge its new initial member counts separately to
the reconstruction. Subsequent deletions still pay only for their
current paths. Thus the cost charged to the frame is $O(sL^2)$.
Listing the members, routing them and finding the owner on deletion fit
this estimate. For each rank, the edit intervals of all frames born
at that rank are disjoint. Even an unfinished lifetime is paid by
the edits already incorporated at birth. Summing over the $O(L)$
ranks costs $O(TL^3)$.

\head{Spatial changes.}
Let $s$ count separators of a replaced region after insertion.
It contains at most $s+1$ live jobs across all owners. The sum of
member path lengths in reconstructions is $O(sL)$. Thus the new
initial charges, including the allowance for later changes, and
the enumeration and reconstruction work cost $O(sL^2)$ altogether.
Even $O(L)$ ancestor work in each of $O(L)$ frames fits, since
the ancestor maps are kept. A tree built by medians has at most
$s_0/2$ separators on either side when its size is $s_0$. For the
first violation after $h$ insertions below this node,
\[
  s_0/2+h>3(s_0+h)/4,\qquad s=s_0+h<2h .
\]
Pay by one credit at each ancestor per insertion. No credit at a
replaced node is used again. The same count pays for one new
separator in the case of no violation. Thus $\sum s=O(TL)$ and
spatial changes cost $O(TL^3)$. Deletions never decrease separator
counts within an epoch.

\head{The baseline.}
For an epoch starting with $m_0$ jobs and running for $t$ edits,
apply the first inequality of \eqref{life} to its original baseline
nodes. The initial constant costs occur at $O(m_0+1)$ nodes, and
deletion path lengths sum to $O(tL)$. The last potentials of nodes
still present sum to $O(m_0+t)$ by the unit-load case of
Lemma~\ref{pack}. For nodes retired in a spatial replacement their
last potentials sum to $O(s)$ on the old region by the same argument
on the balanced tree before insertion. These charges fit the
replacement bound. Nodes first created inside replacements use the
ordinary initial member charge. The baseline thus costs
$O((m_0+1)L+tL^2)$ plus spatial charges. At $t=0$ this also proves
the preprocessing bound, including comparison sorting and index
construction. Every later opening follows $n$ edits and starts with
at most $n$ live jobs. Their total opening sizes including the
constant terms are $O(T)$.
All the operations used in this estimate, including building the
trie one path at a time, initialize only the records touched.
In particular the initial work remains $O((m+1)L)$ even when $n$
is much larger than $m$.

\subsection{Space during rebuilding}

Store the persistent directories, run trees, locators, owner trees
and frame stack in an append-only arena. Every link refers to an
earlier record in that arena. Keep the separator tree and handle trie
outside it. The arena counts obsolete records until its next renewal.
The input, pending commands, median plan, path and active call stack
are separate. A command list can be emitted right first by prepending
entries. Once its length is known, recursively consume the first half
and then the second, using the start of the second part as divider.
This builds the median plan in linear time without random access to
the list.

\head{Measuring growth.}
Maintain a counter for the last fresh construction and a second counter
$\delta$ for later additions, initially zero. They count structural
work that can create records. In particular, count one per visited
constructor, including a skipped branch, add the charges of recursive
calls and include the cost of applying each group of commands.
If the plan has $p$ construction ticks and assembly takes $j$ ticks,
a repair charges $1+2p+j$ for growth. A plan leaf costs one tick and
a fork one plus the two child costs. Assembly counts a leaf once and
a fork once plus both child costs and the costs of clipping and fusing
the sources. During collection the charge is $1+e+p+j$ with $e$ the
cost of enumerating the sparse runs. The tests for choosing commands
are included in time. They do not write arena records. These counters
are computed on return from the subcalls. A fixed number of actual
appends per structural unit suffices, since an elementary constructor
writes a bounded number of heads. The growth increment is at most
twice the corresponding work.

The packing and application estimates in Section~4 give $O(n)$
growth per pass, even if no intermediate version is reclaimed. An
insertion may transport all frames, or a deletion may revise all of
them, followed by a single carry construction. A fresh baseline also
fits one pass. Choose a linear bound $H$ for a pass and $D=1+H$.
The checked choice is $H=14\cdot10^{12}n$. For clarity, the integer
packing proof uses $W(z)=\lfloor256\sqrt z\rfloor$ and bounds a spatial
traversal of load $a$ and volume $M$ by
$1+410000000\,W(4aM)$ structural units. A rank-$r$ frame with
younger total width $b$ has at most its current membership plus $2b$
anchors at the root. Each deletion adds at most one and removes
at most one member, and joining younger frames preserves their total
width. Hence $4\cdot 2^r$ suffices even for one extra unit through
the last edit. The resulting frame allowances $Q_r$ in
\file{LiveQuota.lean} satisfy $4Q_r\le3Q_{r+1}$ and sum to at most
$H$.

\head{Evacuation.}
If the age has reached $n$, give the epoch reset priority. Otherwise
if the updated $\delta$ is at least $D$, rebuild the frames from oldest
to newest into an empty arena. For a local empty batch borrow the
freshly rebuilt older roots. Otherwise descend on the members and
recreate the indices. At a high node read the sparse runs in order,
translating a blank to a clear and a paint to the same constant.
Assemble on the new base without any keep operation.
Lemma~\ref{inherit} proves exactness. Empty batches can discard
even a nonempty mask, since avoidance is then automatic. Proof
anchors and their potential can be left unchanged. Every installed
reference belongs to the new arena.

The number of commands per copied high page is bounded by its sparse
run count. Lemmas~\ref{pack} and~\ref{bulk}, using the new base as
the sole nontrivial source, pay for the copy and all temporary nodes
in $O(n)$ work. The checked copy work fits $D$ and is paid from the
discharged counter. Before the edit the fresh charge is at most $D$
and $\delta<D$. The edit adds at most $2H$, so at most $4D$ are
needed even before renewal. The new arena adds at most $D$. Both
banks therefore fit simultaneously. Record every release against
the acquisition of the same unit of storage. Even dropping a whole
bank costs at most the amount previously acquired. Each ordinary
evacuation needs another $D$ of growth before it can recur. The epoch
rule charges its own renewal to $n$ elapsed edits. These arguments
also cover a renewal at the last edit of a sequence.

\head{Other storage.}
The sparse trie and spatial tree use $O(n)$ nodes. Spatial insertion
can keep the entire old path and replaced subtree until the new tree
is complete. A reset can keep the intermediate tree and trie as well.
Assignments reuse the trie path, reserving the parent while updating
a child. Sorting, partitioning and enumeration use $O(n)$ temporary
cells by releasing consumed lists and retaining disjoint pending
parts. The recursion for one repair has at most linearly many nodes
even when its splits are unbalanced. It uses one reusable search path
and can finish before the next repair. Suspended spatial and frame
traversals need at most $O(L^2)=O(n)$ path cells. This completes the
asymptotic proof of Theorem~\ref{main}.

\section{The checked comparison machine}\label{machine}

\subsection{Operational units}

The executable state consists of the two handle-stack fields, an
arena, roots for separators, slots and frames, the age, two growth
counters and the cached answer. A call to the core starts with a
request and an empty continuation stack. One step of \file{Engine.next}
dispatches a request, puts a continuation on the stack, or delivers
a result to a continuation or to the caller. The program has 73 request
cases, 131 continuation cases and 32 result types. Searching, sorting,
partitioning, emitting commands, applying a plan and evacuating all
iterate by transitions of this machine. There are no callback parameters.
A call has a clock of $256\cdot10^{18}n^4$ for termination. The proof
shows that legal inputs reach the return state within this clock.
Only executed steps are charged.

One case is a fixed block of the primitives of Section~1. In the
denotational description a reference carries the object it denotes.
An array access is indexed and appending a singleton writes at the
cursor. Other lists use linked heads. Lengths, numbers of vertices,
trie and plan sizes, and the saved stack size are available as cached
fields. A new node combines the sizes of its immediate children.
The stack size changes on push and pop. Endpoints occupy separate
key words. The bound for numerical words is $117+4d$ bits. The
capacity parameter includes $d$, which can also be computed once
by halving in $O(L)$ time. The sequence length need never fit in a word.

\head{Measuring space.}
A lossless record encoding budgets four words per field for tags,
values or references, cached lengths and links, plus sixteen control
words per record. The layouts fit 4096 words per record. All pointed-to
objects are charged separately. Let $i$ be the input length of the
core call (one for an edit), $b$ the combined bank lengths immediately
before release, $h$ the high point of active scratch, $p$ the incoming
host size (separators and slots), and $f$ the number of host records
created. The reported core peak in words is
\[
                4096(32+i+b+h+p+f).
\]
The public interface adds $4096(9+3m)$ at opening and $4096(8+g)$
at an edit with $g$ previously free handles on the stack.
Fixed address ranges for the two banks, host, scratch, input,
handles, output and locals each allow $32\cdot10^{18}n$ records.
The ranges have disjoint injective addresses. They can be reserved
once for the whole sequence.

To see why the charges suffice, follow one execution including its
halt. Either the bank cursors are unchanged, or the live bank grows by
at most five records, or the old bank freezes and the new one starts
empty. Every older view is a prefix of an available bank. Spatial nodes
are listed in reverse allocation order. New children are already backed
when a parent is made. Trie updates retain siblings and the reserved
parent while descending. A lookup cursor is backed by its owner, and
the duplicate during evacuation can use the same trie. In one step
the slot pool has an unchanged part up to permutation, and all new slot
heads and spatial nodes together number at most one. Net growth is
covered by the host acquisitions. This gives one host history for
the whole call.

Owned buffers are included in the scratch count. Each borrowed path
is empty or a suffix of an owned path lower on the stack. The machine
reserves four additional scratch records per step plus any input leases
at setup and build. At the instant before release the scratch count is
at most the larger of the adjacent occupancies plus four. This follows
by checking the input and output fields of each case, including the
leases in the output at the two exceptional steps. The sum of scratch
acquisitions in $t$ steps is at most $1+7t$, since the input walks pay
for those copies. All are released by halt. These checks account for
the overlaps within the displayed peak, including the old and new
versions at a reset. The theorem checks these storage relations for
the actual encoded fields at every time, with the same bank and host
histories throughout a call.

\head{Time and disposal.}
Charge a unit per core step and per acquired or released pooled record.
The cache read takes two steps with one active record. The public
labeling pass takes $2m+3$ steps including return, and each public edit
uses two additional steps with at most one free-stack transfer.
For the entire execution write $S$ for steps including these public
operations and reads, $A$ for acquisitions, $R$ for releases up to
delivery, and $U$ for the records still owned at the end. The proof
gives
\[
                 A=R+U,\qquad S+A+R+U=S+2A .
\]
Indeed the initial pools are empty. Every scratch reservation is
returned, bank writes account for the final live bank and discarded
cells, and incoming plus new host records equal outgoing plus cleared
paths and retired records. The same equality holds for pushes and
pops of the free stack. Adding the call identities cancels all
intermediate occupancies. A bank can be released by resetting its
cursor, and a discarded tree can be traversed once using links in
its discarded records. The charge allows a unit for every released
record, including all $U$.

\subsection{Statement and correspondence}\label{lean}

The main declaration is \file{Interval.Live.Engine.Census.scheduler}
in \file{Interval/CensusTheorem.lean}. For every ordered domain,
positive $n$, initial list of length $m\le n$ and admissible list of
$T$ requests it proves the preceding invariants and the following
bounds. With $C=32\cdot4096\cdot10^{18}$, let $W$ and $P$ be the sum of
the work fields and the maximum of the peak fields in the public
replies, respectively. Then
\begin{align*}
 W+U &= S+2A \le CL(m+1)+CL^3T+(2m+3)+4T,\\
 P &\le 8Cn .
\end{align*}
The same space bound covers the eight reserved ranges. The constants
are loose and do not predict practical memory use.

\head{Quantifiers.}
Positive length is part of the input type. The initial handles and
endpoints are checked in list order. The predicate \file{Online.Admissible}
tests spare capacity or liveness using the deterministic handle policy.
The conclusion \file{Online.Checks} applies the returned handle to
the reference multiset. It requires a feasible subcollection attaining
the answer and domination of every feasible subcollection, as well as
agreement with the two-step read, at every prefix including the empty
prefix. Positive length makes a repeated occurrence incompatible with
itself. Equal jobs with different handles are separate objects. The
proof applies to every finite prefix of an adaptive sequence. The
worker never receives the future input, the reference multiset or
the proof lists.

\head{From the mathematical estimates to the loop.}
The formal proof uses integer square-root estimates in Section~4
and accounts for potential by a balance rather than by grouping
completed lifetimes. Here are details of the translation.
Let $c$ denote the sum of cut counts, $s$ the separator count, $a$
the age and $J$ the sum over separators with child sizes $i,j$ of
$2\max(0,|i-j|-1)$. The balance $M$ satisfies
\begin{align*}
 M+c={}&2048(s+1)+512La+16384LJ\\
 &+\sum_{r\ \mathrm{present}}(d+1-r)(1024L+2)2^r .
\end{align*}
The first term pays for the baseline by packing. For other frames the
cut count is at most four times the total load over the levels. The
younger widths sum to less than the frame width, giving room in the
age and rank terms. The sign of $c$ matters. A gain in cuts permits
extra work and reduces the remaining balance.

In \file{LiveRevise.lean}, the path induction at height $h$ bounds
the work plus $B$ times the old cut count by $B$ times the new count
plus $16B(h+1)$, where $B=60000L$. A carry reduces the remaining
rank allowance on each merged unit of width. Moving $k$ old separators
gives $J_{\rm new}+k\le J_{\rm old}+2h$ in the accounting
for moved separators. Median subtrees have zero skew and an unchanged
ancestor increases its skew by at most two. These are the local
payments used in \file{LiveEdit.lean}. Before collection, the edit
work plus $BM_{\rm new}$ is at most $B(M_{\rm old}+302000L^2)$.
Across epochs the proof uses $3BM+\delta+15000Ba$. The factor three
covers work and the growth increment of at most twice the work.
The age term pays for the next reset including its new credit.
The resulting structural bounds are $6400B(m+1)$ for opening and
$B(3\cdot302000L^2+15001)$ per edit, including evaluation at the root.

For the addressed worker, \file{PhysMeasure.lean} bounds measured
traversal work plus outgoing liability by incoming liability plus
22 times structural work. Each recursive operation is implemented by
a finite sequence of dispatches around its recursive calls.
Induction on these traversals in the \file{Step} modules bounds the
number of core transitions by 256 times traversal time and the stack
by 128 times traversal scratch. The simulation includes the actual
halt and the absence of a timeout. The instrumented loop erases to
that same driver. The \file{Device} modules charge the additional
acquisitions and releases and prove the stream estimate with constant
$C$ for explicit slots. The public handle rule and a final disposal
of its remaining stack give the displayed public estimate.
\file{Format.scheduler} joins the answers, encodings, operand widths
and charge equations. \file{Census.scheduler} adds the simultaneous
storage histories of Section~\ref{machine}. Thus the charge is for
the worker returning the stated answers.

\clearpage
\subsection{Scope and reproducibility}

\head{Scope.}
The theorem is about this explicit machine with typed references and
the primitive costs stated above. The interpretation of one fixed
dispatch as a bounded number of word operations is a model convention.
There is no compiler or native allocator verification. In particular
the Lean representation of arrays by lists does not give the indexed
cost in the Lean interpreter. The result fixes capacity, allows internal
epoch changes and concerns the cardinality alone. It gives no
polylogarithmic bound on an individual edit. It does not include
resizing, window queries, a schedule listing, weights or multiple
machines.

\head{Reading the proof.}
The following files are in \file{lean/Interval/}. The first three
groups concern the mathematical data structure. The remaining groups
connect its transitions to the machine and its public interface.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Files (without the \file{.lean} suffix) & Main obligation\\
\midrule
\file{LiveQuery}, \file{LiveRevise} & Thresholds and exact repair\\
\file{LiveGeometry}, \file{LiveEdit} & Mass of repairs and cost per edit\\
\file{LiveEpoch} & Credit through renewal\\
\file{PhysMeasure}, \file{StepProgram} & Traversal charges and dispatch\\
\file{DeviceVerified}, \file{OnlineWorker} & Execution and the handle interface\\
\file{FormatTheorem}, \file{CensusCall} & Encoding and simultaneous storage\\
\file{CensusTheorem} & Combined theorem\\
\bottomrule
\end{tabular}
\end{center}

\head{Reproducibility.}
Use Lean 4.24.0 with its bundled standard library. From the accompanying
project directory run \file{(cd lean && bash verify.sh --fresh)}.
The proof is checked against a separate contract in \file{Challenge.lean}
using the shared machine vocabulary. The axiom reports allow only
\file{propext}, \file{Classical.choice} and \file{Quot.sound}.
The optional \file{bash verify/replay.sh} runs independent predecessor
dynamic programming and exhaustive small-instance tests. It also
checks storage and release counts on short runs. Separate stress
tests change a growth counter to exercise evacuation. Those injected
states lie outside the legal-input comparison. No test output is
a premise of a proof.

\end{document}